\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage{microtype}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\hypersetup{pdftitle={Counterexamples to two conjectures of Aires and Kahn on average heights in posets},pdfauthor={Benoit Vignali}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{akconj}{Conjecture (Aires--Kahn~\cite[Conj.~12.5]{AK25})}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\P}{\mathbb{P}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\sd}{\operatorname{sd}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\WthreeScanN}{93}

\newcommand{\taustar}{0.9063}
\newcommand{\gstar}{0.12237}
\newcommand{\codedoi}{\url{https://doi.org/10.5281/zenodo.25323314}}

\title{Counterexamples to two conjectures\\ of Aires and Kahn on average heights in posets}
\author{Benoit Vignali\thanks{Independent researcher, France. ORCID 0009-0007-3541-4077.}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
We show that deleting one element from a finite poset can change the normalized average heights of the other elements by a total of order $\sqrt n$, where $n$ is the number of elements. This disproves both parts of a conjecture of Aires and Kahn, which predicted a total change of at most $(n-1)/(n+1)$ for normalized heights and of at most $n-1$ for the positive parts of the changes in raw heights. The counterexamples are four-layer posets, certified in exact arithmetic; the smallest ones, with $68$ and $108$ elements, are formally verified in Lean~4. Replacing the layers by chains gives posets of width three with the same total change. Since Barritz proved the conjecture in width two, width three is the threshold. These posets also disprove two parts of a companion conjecture of Aires and Kahn on individual changes. Conversely, the total change never exceeds $\sqrt{(n-1)/12}$. Finally, the bound $\frac12-\frac1{n+1}$ suggested by the case of a least element holds for series-parallel posets but fails in general.
\end{abstract}



\section{Introduction}

Let $P$ be a finite poset with $n=|P|$ elements. For a uniformly random linear extension $f\colon P\to\{1,\dots,n\}$, the \emph{average height} of $y\in P$ is $h_P(y)=\E f(y)$; we also write $H_P(y)=h_P(y)/(n+1)$. Average heights are a classical tool in the study of balancing problems for linear extensions~\cite{KS84,Win82}. In a recent paper revisiting these problems, Aires and Kahn~\cite[\S12]{AK25} asked how much the average heights can move under a small change of $P$. For $x\in P$, write $Q=P-x$ for the induced subposet on the other $n-1$ elements, so that $H_Q(y)=h_Q(y)/n$.

\begin{akconj}
For any $P$ and $x$:
\begin{itemize}
\item[(a)] $\sum_{y\neq x}\max\{h_P(y)-h_{P-x}(y),0\}\le n-1$;
\item[(b)] $\sum_{y\neq x}|H_P(y)-H_{P-x}(y)|\le (n-1)/(n+1)$.
\end{itemize}
\end{akconj}

The authors add that, as far as they know, (a) could still hold with the summand replaced by $|h_P(y)-h_{P-x}(y)|$, and that both parts are exact if $x$ is a least or greatest element and true if $x$ is minimal or maximal~\cite[p.~22]{AK25}. For $x$ a least element, every $y\neq x$ moves up by exactly one position, so (a) is an equality there. In (b), however, the same example gives $\sum_y|H_P(y)-H_Q(y)|=\frac{n-1}{2(n+1)}$, half the printed bound; thus, for a least element, equality holds in (a) but not in (b) (as also noted in~\cite[\S7.1]{Bar26}); for a greatest element the sum in (a) is $0$. Barritz~\cite[Theorem~1]{Bar26} proved (b) and the absolute-value variant of (a), hence also (a), for posets of width at most two. We read (b) with each height normalized by the size of its own poset plus one, as in~\cite[\S12]{AK25}. If instead both heights are divided by $n+1$, then (b) is equivalent to the absolute-value variant of (a) and is attained by a least element; it fails as well, with smallest counterexamples of sizes $49$ and $44$ in our two families (\hyperref[prop:cert]{Proposition~\ref*{prop:cert}}).

Write
\[
D(P,x)=\sum_{y\neq x}|H_P(y)-H_Q(y)|.
\]
Our main result is that $D$ is of order $\sqrt n$ in the worst case.

Our examples are blow-ups of a five-element poset (\hyperref[fig:M]{Fig.~\ref*{fig:M}}): $x$ lies between a lower block $I$ and an upper block $J$, and two further blocks $R_1>I$ and $R_2<J$ are incomparable to $x$. In the family $M(k_1,k_2,k_3,k_4)$ the four blocks are antichains of sizes $k_1,\dots,k_4$, and $M_k=M(k,k,k,k)$; in the family $C(k_1,k_2,k_3,k_4)$ they are chains.

\begin{theorem}[Main theorem]\label{thm:main}
\begin{itemize}
\item[(i)] \emph{(Lower bound.)} For the poset $M_k$ of Definition~\ref{def:M}, with $n=4k+1$ elements, and its middle element $x$,
\[
\lim_{k\to\infty}\frac{D(M_k,x)}{\sqrt n}=\frac{\pi-2}{4\sqrt{2\pi}}\approx0.11386
\]
and $\sum_{y\neq x}\max\{h_P(y)-h_Q(y),0\}\ge \frac{n+1}{2}D(M_k,x)$. Unequal layer sizes raise the limit to $\gstar\ldots$ (\hyperref[thm:shift]{Theorem~\ref*{thm:shift}}). Hence both parts of the conjecture, and the absolute-value variant of (a), fail for all large $k$.
\item[(ii)] \emph{(Explicit counterexamples.)} Within the four-layer family $M(k_1,k_2,k_3,k_4)$ of Definition~\ref{def:M}, smallest counterexamples have $n=68$ for (b), $n=49$ for the absolute-value variant of (a), and $n=108$ for (a). They are listed in \hyperref[prop:cert]{Proposition~\ref*{prop:cert}}; the violations are certified in exact rational arithmetic and formally verified in Lean~4, and the minimality is computer-assisted.
\item[(iii)] \emph{(Upper bound.)} For every finite poset $P$ and every $x\in P$,
\[
D(P,x)\le\sqrt{\frac{n-1}{12}},\qquad \sum_{y\neq x}|h_P(y)-h_Q(y)|\le (n+1)\sqrt{\frac{n-1}{12}}+\frac{n-1}{2}.
\]
\item[(iv)] \emph{(Width three.)} Replacing each antichain of $M(k_1,k_2,k_3,k_4)$ by a chain gives a poset $C(k_1,k_2,k_3,k_4)$, of width three when $k_2,k_4\ge1$ (Definition~\ref{def:C}), with the same value of $D$ (\hyperref[prop:width3]{Proposition~\ref*{prop:width3}}). Hence (i) holds for the width-three posets $C_k$, and both parts of the conjecture and the absolute-value variant of (a) fail in width three. The smallest width-three counterexamples in this family are also listed in \hyperref[prop:cert]{Proposition~\ref*{prop:cert}}.
\end{itemize}
Consequently $\max_{P,x}D(P,x)=\Theta(\sqrt n)$, and the maxima of the positive-part sum in (a) and of its absolute-value variant are $\Theta(n^{3/2})$.
\end{theorem}

The lower bound comes from an exact formula (Theorem~\ref{thm:M}): on $M_k$ the whole effect reduces to a two-dimensional integral, $D(M_k,x)=(2k+1)\Var W/(2\E W)$ for an explicit random variable $W$. The mechanism is a fluctuation effect. Projecting the uniform measure on $\cO(P)$ to the coordinates of $Q$ gives the uniform measure on $\cO(Q)$ re-weighted by the length $W$ of the interval of positions available to $x$, and deleting $x$ removes this weight; when $W$ fluctuates on the scale of its mean, the $\Theta(n)$ elements that interact with $x$ through the two extreme values move by $\Theta(n^{-1/2})$ each.

The case of a least element suggests that the sharp form of (b) might be $D(P,x)\le\frac12-\frac1{n+1}$. An exhaustive computation over all posets with at most $8$ elements finds no exception, and equality only when $x$ is a least or greatest element. This sharp form is true for series-parallel posets (Theorem~\ref{thm:SP}), but $M_4$, with $17$ elements, already violates it. The scalar bound for series-parallel posets follows from an ordinal-sum inequality of Barritz~\cite[\S6.2]{Bar26}; we strengthen it by bounding the rising and falling changes separately.

Width three is the first width where the conjecture can fail: Barritz~\cite{Bar26} proved both parts, and the absolute-value variant of (a), in width two. So $\max D$ jumps from below $1$ in width two to order $\sqrt n$ in width three. The same width-three posets also disprove parts (a) and (b) of the companion Conjecture~12.6 of Aires and Kahn, on individual changes along long chains or at large cover-graph distance (\hyperref[cor:126]{Corollary~\ref*{cor:126}}).

\hyperref[sec:prelim]{Section~\ref*{sec:prelim}} recalls the order polytope and gives a covariance formula for the changes. \hyperref[sec:M]{Section~\ref*{sec:M}} studies the four-layer family and proves parts (i), (ii) and (iv) of \hyperref[thm:main]{Theorem~\ref*{thm:main}} together with \hyperref[cor:126]{Corollary~\ref*{cor:126}}, and \hyperref[sec:R]{Section~\ref*{sec:R}} proves part (iii). \hyperref[sec:SP]{Section~\ref*{sec:SP}} treats series-parallel posets, \hyperref[sec:lean]{Section~\ref*{sec:lean}} describes the formal verification, and \hyperref[sec:open]{Section~\ref*{sec:open}} lists open questions.

\section{The order polytope and a covariance formula}\label{sec:prelim}

The \emph{order polytope} of a poset $T$ is $\cO(T)=\{X\in[0,1]^T: X_y\le X_z\text{ whenever }y<z\}$~\cite{Sta86}. Its volume is $e(T)/|T|!$, where $e(T)$ is the number of linear extensions. If $X$ is uniform on $\cO(T)$, then $\E X_y=h_T(y)/(|T|+1)=H_T(y)$~\cite[eq.~(17)]{AK25}, and more generally $\E\min_{y\in B}X_y=\E\min_{y\in B}f(y)/(|T|+1)$ and $\E\max_{y\in B}X_y=\E\max_{y\in B}f(y)/(|T|+1)$ for every nonempty $B\subseteq T$, where $f$ is a uniform linear extension. Indeed, $\cO(T)$ is the union, up to null sets, of the simplices $\{X_{\sigma(1)}<\dots<X_{\sigma(|T|)}\}$ over linear extensions $\sigma$, and inside each simplex the sorted coordinates are the order statistics of $|T|$ independent uniform variables.

Fix $P$, $x$ and $Q=P-x$, and let $m=n-1$. Write $\nu$ for the uniform probability measure on $\cO(Q)$. Let $I=\{y:y<x\}$ and $J=\{y:y>x\}$, and on $\cO(Q)$ put
\[
L=\max_{i\in I}X_i\ (L=0\text{ if }I=\varnothing),\qquad U=\min_{j\in J}X_j\ (U=1\text{ if }J=\varnothing),\qquad W=U-L\ge0.
\]

\begin{lemma}\label{lem:cov}
For $y\in Q$, write $\Delta_y=H_P(y)-H_Q(y)$. Then
\[
\Delta_y=\frac{\Cov_\nu(X_y,W)}{\E_\nu W},\qquad \E_\nu W=\frac{e(P)}{n\,e(Q)},\qquad \sum_{y\in Q}\Delta_y=\tfrac12-H_P(x).
\]
\end{lemma}

\begin{proof}
A point of $\cO(P)$ is a point $X\in\cO(Q)$ together with a value $X_x\in[L(X),U(X)]$. So the image of the uniform measure on $\cO(P)$ under the projection to $\cO(Q)$ has density $W/\E_\nu W$ with respect to $\nu$, and $\E_\nu W=\vol\cO(P)/\vol\cO(Q)=e(P)/(n\,e(Q))$. Hence $H_P(y)=\E_\nu[X_yW]/\E_\nu W$, while $H_Q(y)=\E_\nu X_y$. For the last identity, $\sum_{y\in P}H_P(y)=\frac{n}{2}$ and $\sum_{y\in Q}H_Q(y)=\frac{n-1}{2}$.
\end{proof}

\begin{remark}\label{rem:raw}
Raw heights are recovered from $h_P(y)-h_Q(y)=(n+1)\Delta_y+H_Q(y)$, with $0<H_Q(y)<1$ and $\sum_{y\in Q}H_Q(y)=\frac{n-1}{2}$.
\end{remark}

\section{The four-layer counterexample}\label{sec:M}

\begin{definition}\label{def:M}
For integers $k_1,k_3\ge1$ and $k_2,k_4\ge0$, let $M(k_1,k_2,k_3,k_4)$ be the poset on the disjoint union of antichains $I,R_1,J,R_2$ of sizes $k_1,k_2,k_3,k_4$ and one more element $x$, with the relations
\[
I<x<J,\qquad I<R_1,\qquad R_2<J
\]
(every element of the first set below every element of the second), together with $I<J$, which follows by transitivity. Put $M_k=M(k,k,k,k)$, so $n=4k+1$.
\end{definition}

\hyperref[fig:M]{Figure~\ref*{fig:M}} shows the block structure.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[blk/.style={draw,rounded corners,minimum width=1.5cm,minimum height=0.6cm,font=\small},
                    pt/.style={draw,circle,fill=black,inner sep=1.6pt}]
\node[blk] (I) at (0,0) {$I$};
\node[blk] (R1) at (-2.2,1.4) {$R_1$};
\node[pt,label=right:{$x$}] (x) at (0,1.4) {};
\node[blk] (R2) at (2.2,1.4) {$R_2$};
\node[blk] (J) at (1.1,2.8) {$J$};
\draw (I) -- (R1); \draw (I) -- (x); \draw (x) -- (J); \draw (R2) -- (J);
\end{tikzpicture}
\caption{The block structure of $M(k_1,k_2,k_3,k_4)$. Each box is an antichain ($|I|=k_1$, $|R_1|=k_2$, $|J|=k_3$, $|R_2|=k_4$), and a segment between two blocks means that every element of the lower block is below every element of the upper one. The relation $I<J$ follows by transitivity through $x$. Deleting $x$ leaves $I<J$ in place but frees the window between $\max_I$ and $\min_J$. Replacing each box by a chain gives the poset $C(k_1,k_2,k_3,k_4)$ of Definition~\ref{def:C}, of width three when $k_2,k_4\ge1$.}\label{fig:M}
\end{figure}

So $x$ sits between a lower layer $I$ and an upper layer $J$ (\hyperref[fig:M]{Fig.~\ref*{fig:M}}), and each of these layers is adjacent to a further layer incomparable to $x$: $R_1$ above $I$ and $R_2$ below $J$. The layers $R_1$ and $R_2$ make the extreme values $L=\max_I X$ and $U=\min_J X$ fluctuate on the scale $k^{-1/2}$, which is what drives the effect.

\begin{theorem}\label{thm:M}
Let $A,A'$ be independent with density proportional to $a^{k-1}(1-a)^k$ on $[0,1]$, that is, with law $\mathrm{Beta}(k,k+1)$. Let $\nu_2$ be their joint law conditioned on $\{A+A'\le1\}$, and $W=1-A-A'$. Then, for $(P,x)=(M_k,x)$,
\[
\Delta_y=\begin{cases}
\frac{k+1}{2k}\,\delta & y\in I,\\[2pt]
\frac{1}{2}\,\delta & y\in R_1,\\[2pt]
-\frac{1}{2}\,\delta & y\in R_2,\\[2pt]
-\frac{k+1}{2k}\,\delta & y\in J,
\end{cases}\qquad\text{where }\ \delta=-\frac{\Var_{\nu_2}W}{2\,\E_{\nu_2}W}<0,
\]
and therefore
\[
D(M_k,x)=(2k+1)\,\frac{\Var_{\nu_2}W}{2\,\E_{\nu_2}W}.
\]
\end{theorem}

\begin{proof}
Let $X$ be uniform on $[0,1]^Q$ and put $a=\max_IX$, $b=\min_{R_1}X$, $c=\max_{R_2}X$, $d=\min_JX$. The four blocks are independent. The variable $a$ has density $ka^{k-1}$, and given $a$ the other $k-1$ coordinates of $I$ are independent and uniform on $[0,a]$; symmetrically $b$ has density $k(1-b)^{k-1}$ and, given $b$, the rest of $R_1$ is uniform on $[b,1]$, and likewise for $c$ and $d$. The constraints defining $\cO(Q)$ are exactly $a\le b$, $a\le d$ and $c\le d$. They involve only $(a,b,c,d)$, so under $\nu$ the conditional laws of the blocks given their extremes are unchanged. Moreover $W=d-a$ by definition, so the measure $W\,d\nu/\E_\nu W$ of Lemma~\ref{lem:cov} also has these conditional laws.

Integrating out $b\in[a,1]$ and $c\in[0,d]$ gives the joint density of $(a,d)$ under $\nu$:
\[
\propto a^{k-1}(1-a)^k\,d^k(1-d)^{k-1}\,\mathbf 1[a\le d].
\]
With $A=a$ and $A'=1-d$, this is the law $\nu_2$, and $W=1-A-A'$.

Block averages are affine in $a$ or in $d$. For $y\in I$, by exchangeability, $\E[X_y\mid a]=\frac1k\bigl(a+(k-1)\frac a2\bigr)=\frac{k+1}{2k}a$. For $y\in R_1$, $\E[X_y\mid b]=\frac1k\bigl(b+(k-1)\frac{1+b}2\bigr)$, which has slope $\frac{k+1}{2k}$ in $b$. Given $a$, the variable $b$ has density proportional to $(1-b)^{k-1}$ on $[a,1]$ under both measures, so $\E[b\mid a]=\frac{1+ka}{k+1}$, with slope $\frac{k}{k+1}$ in $a$. Put $\delta=\E_P a-\E_\nu a$, where $\E_P$ denotes expectation under $W\,d\nu/\E_\nu W$. Then $\Delta_y=\frac{k+1}{2k}\delta$ on $I$ and $\Delta_y=\frac{k+1}{2k}\cdot\frac{k}{k+1}\delta=\frac\delta2$ on $R_1$.

The exchange $\varphi$ of $I\leftrightarrow J$ and $R_1\leftrightarrow R_2$, fixing $x$, is an isomorphism from $M_k$ onto its dual. So $X\mapsto 1-X\circ\varphi$ preserves the uniform measures on $\cO(P)$ and on $\cO(Q)$, whence $H(\varphi(y))=1-H(y)$ for $P$ and for $Q$, and $\Delta_{\varphi(y)}=-\Delta_y$. This gives the values on $J$ and $R_2$. Finally $\delta=\Cov_{\nu_2}(A,W)/\E_{\nu_2}W$. Since $(A,A')$ is exchangeable under $\nu_2$, $\Cov(A,W)=\frac12\Cov(A+A',W)=\frac12\Cov(1-W,W)=-\frac12\Var W$. Summing $|\Delta_y|$ gives $2k|\delta|\bigl(\frac{k+1}{2k}+\frac12\bigr)=(2k+1)|\delta|$.
\end{proof}

\begin{theorem}\label{thm:Minf}
As $k\to\infty$, $\sqrt k\,\E_{\nu_2}W\to\frac1{\sqrt{2\pi}}$ and $k\,\E_{\nu_2}W^2\to\frac14$. Consequently
\[
\frac{D(M_k,x)}{\sqrt k}\to\frac{\pi-2}{2\sqrt{2\pi}},\qquad \frac{D(M_k,x)}{\sqrt n}\to\frac{\pi-2}{4\sqrt{2\pi}}\approx0.11386.
\]
\end{theorem}

\begin{proof}
The law $\mathrm{Beta}(k,k+1)$ is the law of the $k$-th smallest of $2k$ independent uniform variables. Hence, for $0\le t\le\frac12$, $\P(A\ge\frac12+t)=\P(\mathrm{Bin}(2k,\frac12+t)\le k-1)\le e^{-4kt^2}$ by Hoeffding's inequality, the deviation from the mean being at least $2kt$. The same computation gives $\P(A\le\frac12-t)=\P(\mathrm{Bin}(2k,\frac12-t)\ge k)\le e^{-4kt^2}$. For $A,A'$ independent (not conditioned), $Z_k:=\sqrt k(1-A-A')$ therefore satisfies $\P(|Z_k|\ge s)\le4e^{-s^2}$ for all $k$, so the moments of $|Z_k|$ are bounded uniformly in $k$. Writing $A=G/(G+G')$ with independent $G\sim\Gamma(k)$ and $G'\sim\Gamma(k+1)$, the central limit theorem gives $\sqrt k(A-\frac12)\to N(0,\frac18)$ in law, hence $Z_k\to Z\sim N(0,\frac14)$. By uniform integrability, $\E(Z_k)_+^j\to\E Z_+^j$ for $j=1,2$, and $\P(Z_k>0)\to\frac12$. Since $\nu_2$ is the law of $(A,A')$ conditioned on $\{Z_k\ge0\}$,
\[
\sqrt k\,\E_{\nu_2}W=\frac{\E(Z_k)_+}{\P(Z_k>0)}\to\frac{1/(2\sqrt{2\pi})}{1/2}=\frac1{\sqrt{2\pi}},\qquad k\,\E_{\nu_2}W^2=\frac{\E(Z_k)_+^2}{\P(Z_k>0)}\to\frac{1/8}{1/2}=\frac14.
\]
By Theorem~\ref{thm:M},
\[
\frac{D(M_k,x)}{\sqrt k}=\frac{2k+1}{2k}\cdot\frac{k\E W^2-(\sqrt k\,\E W)^2}{\sqrt k\,\E W}\to\Bigl(\frac14-\frac1{2\pi}\Bigr)\sqrt{2\pi}=\frac{\pi-2}{2\sqrt{2\pi}},
\]
and $\sqrt n/\sqrt k\to2$.
\end{proof}

The symmetric shape is not the best one. Making the layers $R_1,R_2$ larger than $I,J$ by a suitable multiple of $\sqrt k$ shifts the window $W$ to the right, at the scale of its fluctuations, and this increases the constant.

\begin{theorem}\label{thm:shift}
Fix $\tau\in\mathbb R$, put $\ell_k=k+\lfloor\tau\sqrt k\rfloor$ and, for $k$ large enough that $\ell_k\ge0$, $P_k=M(k,\ell_k,k,\ell_k)$, so $n=2k+2\ell_k+1$. Then
\[
\lim_{k\to\infty}\frac{D(P_k,x)}{\sqrt n}=g(\tau):=\frac14\cdot\frac{\Var(T\mid T>0)}{\E(T\mid T>0)},\qquad T\sim N(\tau,1).
\]
Here $g(0)=\frac{\pi-2}{4\sqrt{2\pi}}$, and $g$ has a unique maximum on $\mathbb R$, at $\tau^*=\taustar\ldots$, where $g(\tau^*)=\gstar\ldots$ (decimals computed numerically).
\end{theorem}

\begin{proof}
The proof of \hyperref[thm:M]{Theorem~\ref*{thm:M}} applies verbatim to $M(k,\ell,k,\ell)$. Before the constraint $a\le d$ is imposed, the blocks $I<R_1$ and $R_2<J$ are independent, and $a$ and $1-d$ are independent with density proportional to $t^{k-1}(1-t)^\ell$; then one conditions on $a\le d$. Given $a$, each element of $R_1$ is uniform on $[a,1]$, so has conditional mean $\frac{1+a}2$. With $A,A'$ independent $\mathrm{Beta}(k,\ell+1)$ conditioned on $A+A'\le1$ and $W=1-A-A'$, this gives
\[
D(M(k,\ell,k,\ell),x)=(k+\ell+1)\,\frac{\Var W}{2\,\E W}.
\]
Write $\ell=\ell_k$ and $q=k/(k+\ell)$. The variable $A$ is the $k$-th smallest of $k+\ell$ independent uniforms, so Hoeffding's inequality gives $\P(A\ge q+t)=\P(\mathrm{Bin}(k+\ell,q+t)\le k-1)\le e^{-2(k+\ell)t^2}$ for $0\le t\le1-q$ and $\P(A\le q-t)=\P(\mathrm{Bin}(k+\ell,q-t)\ge k)\le e^{-2(k+\ell)t^2}$ for $0\le t\le q$; beyond these ranges the probabilities vanish. For $A,A'$ independent and $k$ large enough that $\ell\ge0$, the variable $Y_k=\sqrt k(1-A-A')-\sqrt k(1-2q)$ therefore satisfies $\P(|Y_k|\ge s)\le4e^{-s^2/2}$. Moreover $\sqrt k(1-2q)=\sqrt k\,\frac{\ell-k}{k+\ell}\to\frac\tau2$, and, writing $A=G/(G+G')$ with $G\sim\Gamma(k)$ and $G'\sim\Gamma(\ell+1)$ independent, the central limit theorem gives $(G-k)/\sqrt k\to N(0,1)$ and $(G'-\ell-1)/\sqrt k\to N(0,1)$ (sums of $k$ and $\ell+1$ independent exponentials, with $\ell/k\to1$); expanding $u/(u+v)$ at $(1,1)$, with gradient $(\frac14,-\frac14)$, and Slutsky's lemma give $\sqrt k(A-q)\to N(0,\frac18)$. Hence $Z_k=\sqrt k(1-A-A')$ converges in law to $Z\sim N(\frac\tau2,\frac14)$, with tails bounded uniformly in $k$. As in the proof of \hyperref[thm:Minf]{Theorem~\ref*{thm:Minf}}, $\E(Z_k)_+^j\to\E Z_+^j$ for $j=1,2$ and $\P(Z_k>0)\to\P(Z>0)>0$. Hence
\[
\frac{D(P_k,x)}{\sqrt k}=\frac{k+\ell+1}{2k}\cdot\frac{k\E W^2-(\sqrt k\,\E W)^2}{\sqrt k\,\E W}\to\frac{\Var(Z\mid Z>0)}{\E(Z\mid Z>0)},
\]
and $\sqrt n/\sqrt k\to2$. With $Z=T/2$ this is $g(\tau)$. For $\tau=0$, $\E(T\mid T>0)=\sqrt{2/\pi}$ and $\Var(T\mid T>0)=1-\frac2\pi$, which gives $g(0)=\frac{\pi-2}{4\sqrt{2\pi}}$. With $\lambda=\psi(\tau)/\Phi(\tau)$, where $\psi$ and $\Phi$ are the standard normal density and distribution function, one has $\E(T\mid T>0)=\tau+\lambda$ and $\Var(T\mid T>0)=1-\tau\lambda-\lambda^2$; the maximizer is computed from this closed form. Uniqueness: put $\beta=\E(T\mid T>0)$, $v=\Var(T\mid T>0)$ and $r=v/\beta=4g$. Then $\beta'=v>0$, $r=\tau+1/\beta-\beta$ and $r'=1-r(\beta+1/\beta)$. At a stationary point $r''=-r(1-\beta^{-2})\beta'$, so stationary points with $\beta<1$ are strict minima and those with $\beta>1$ strict maxima; at $\beta=1$ one finds $r''=0$ and $r'''<0$, so no extremum. Since $r>0$ and $r\to0$ as $\tau\to\pm\infty$, $r$ has a maximum, and two maxima would force a minimum between them in the region $\beta>1$, where there is none.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(i)]
The limit is Theorem~\ref{thm:Minf}. By Theorem~\ref{thm:M}, $\Delta_y>0$ on $J\cup R_2$, and these elements carry exactly half of $D$. By Remark~\ref{rem:raw}, $h_P(y)-h_Q(y)=(n+1)\Delta_y+H_Q(y)>(n+1)\Delta_y$ there, so the sum in (a) is at least $\frac{n+1}2D(M_k,x)$. This is asymptotic to $\frac{\pi-2}{8\sqrt{2\pi}}n^{3/2}$, which exceeds $n-1$ for large $k$. Similarly $\sum_y|h_P(y)-h_Q(y)|\ge(n+1)D-\frac{n-1}{2}$, by Remark~\ref{rem:raw}.
\end{proof}

\begin{remark}\label{rem:pad}
The family $M_k$ only has $n\equiv1\pmod 4$. For other $n$, add a chain $C_r$ ($r\le3$) above everything: $P'=M_k\oplus C_r$. By the computation in the proof of Proposition~\ref{prop:closure}(iii), $|\Delta'_y|\ge\frac{n+1}{n+r+1}|\Delta_y|-\frac{r\,H_Q(y)}{(n+r)(n+r+1)}$ for $y\in M_k-x$, so $D(P',x)\ge\frac{n+1}{n+r+1}D(M_k,x)-\frac{r}{2}\cdot\frac{n-1}{(n+r)(n+r+1)}$. Raw differences are unchanged on $M_k-x$, and equal to $1$ on $C_r$. Hence $\liminf_{n\to\infty}n^{-1/2}\max_{|P|=n}D(P,x)\ge\frac{\pi-2}{4\sqrt{2\pi}}$, and similarly for the raw sums, over all $n$. The same padding applied to the posets of \hyperref[thm:shift]{Theorem~\ref*{thm:shift}} with $\tau=\tau^*$, whose consecutive sizes eventually differ by at most $6$, so that a chain of at most five elements suffices, gives the lower bound $\gstar$ instead; correspondingly, the raw sums in (a) and in its absolute-value variant are at least $(\frac{\gstar}{2}-o(1))\,n^{3/2}$ and $(\gstar-o(1))\,n^{3/2}$.
\end{remark}

\paragraph{Width three.} The same effect survives when the layers are made as thin as possible.

\begin{definition}\label{def:C}
For integers $k_1,k_3\ge1$ and $k_2,k_4\ge0$, let $C(k_1,k_2,k_3,k_4)$ be the poset on the disjoint union of chains $I,R_1,J,R_2$ of sizes $k_1,k_2,k_3,k_4$ and one more element $x$, generated by these chains and the relations
\[
\max I<x<\min J,\qquad \max I<\min R_1,\qquad \max R_2<\min J,
\]
where $\max$ and $\min$ denote the top and bottom elements of a chain; a relation involving an empty chain is omitted. Put $C_k=C(k,k,k,k)$.
\end{definition}

\begin{proposition}\label{prop:width3}
Let $k_1,k_3\ge1$ and $k_2,k_4\ge0$, and let $x$ be the distinguished element of both posets.
\begin{itemize}
\item[(i)] If $k_2,k_4\ge1$, then $C(k_1,k_2,k_3,k_4)$ has width three.
\item[(ii)] $D(C(k_1,k_2,k_3,k_4),x)=D(M(k_1,k_2,k_3,k_4),x)$, and $H_P(x)$ is the same in both posets.
\end{itemize}
\end{proposition}

\begin{proof}
(i) The chains $I\cup\{x\}\cup J$, $R_1$ and $R_2$ cover $C$, so the width is at most three. In the generated order, an element of $R_1$ is comparable only with $R_1$ and the elements of $I$ (which lie below it), and an element of $R_2$ only with $R_2$ and $J$. Hence any $r_1\in R_1$, $x$ and any $r_2\in R_2$ form an antichain.

(ii) We follow the proof of \hyperref[thm:M]{Theorem~\ref*{thm:M}}, with $a=\max_IX$, $b=\min_{R_1}X$, $c=\max_{R_2}X$, $d=\min_JX$, now the extreme coordinates of the four chains. Under the uniform measure on the order polytope of the four disjoint chains, the chains are independent; the top $a$ of $I$ has density $k_1a^{k_1-1}$, as the maximum of $k_1$ independent uniforms does, and given $a$ the other elements of $I$ are the order statistics of $k_1-1$ independent uniforms on $[0,a]$; likewise for $b$, $c$, $d$. The remaining constraints of $\cO(Q)$ are again exactly $a\le b$, $a\le d$, $c\le d$, and $W=d-a$. So the joint law of $(a,b,c,d)$, under $\nu$ and under $W\,d\nu/\E_\nu W$, is the same as for $M(k_1,k_2,k_3,k_4)$ (if $R_1$ or $R_2$ is empty, condition on $(a,d)$ only, as in the paragraph on exact values below), and in both posets the conditional laws of the blocks given their extremes do not depend on the measure.

Given its extreme, each element $y$ of a chain has a conditional mean that is affine in that extreme with a slope $s_y\ge0$: for the $j$-th element of $I$ from the bottom, $\E[X_y\mid a]=ja/k_1$; for the $j$-th element of $R_1$ above $b$, $b+j(1-b)/k_2$; and symmetrically for $J$ and $R_2$. Hence $\Delta_y=s_y\delta_B$, where $\delta_B$ is the change of the block's extreme between the two measures, and $\sum_{y\in B}|\Delta_y|=|\delta_B|\sum_{y\in B}s_y$. The same holds in $M(k_1,k_2,k_3,k_4)$, and the slope sums agree: for $I$, $\sum_j j/k_1=\frac{k_1+1}{2}=1+\frac{k_1-1}{2}$; for $R_1$, $1+\sum_{j<k_2}\bigl(1-\frac{j}{k_2}\bigr)=\frac{k_2+1}{2}=1+\frac{k_2-1}{2}$; and symmetrically for $J$, $R_2$. Since the values $\delta_B$ coincide, so do the block contributions to $D$. Finally $H_P(x)=\E_P\frac{a+d}{2}$ in both posets.
\end{proof}

The individual changes $\Delta_y$ in $C$ may differ from those in $M$ (along each chain they are proportional to the slopes $s_y$), but the formula of \hyperref[thm:M]{Theorem~\ref*{thm:M}} for $D$, the signs of $\Delta_y$ on each block, and hence Theorems~\ref{thm:Minf} and~\ref{thm:shift}, hold for the chain versions $C(k,\ell,k,\ell)$: $D(C_k,x)/\sqrt n\to\frac{\pi-2}{4\sqrt{2\pi}}$. The proof of \hyperref[thm:main]{Theorem~\ref*{thm:main}}(i) only uses $D$, the signs of $\Delta_y$ on $J\cup R_2$ and Remark~\ref{rem:raw}, so the raw sums of $C_k$ also exceed $n-1$ for large $k$. The individual raw changes $h_P(y)-h_Q(y)$ do depend on the position of $y$ in its chain, so the raw sums of $C$ and $M$ can differ; they are computed exactly below.

\paragraph{Individual changes.} Aires and Kahn also conjectured~\cite[Conj.~12.6]{AK25} that $|h_P(y)-h_{P-x}(y)|=O(1)$ whenever (a) there is a chain $x=x_0<x_1<\dots<x_k=y$ with $k=\Omega(n)$, or (b) the distance between $x$ and $y$ in the cover graph of $P$ is $\Omega(n)$, or (c) $\pi(x)=O(1)$, where $\pi(x)$ is the number of elements incomparable to $x$. The chain version $C_k$ refutes (a) and (b).

\begin{corollary}\label{cor:126}
In $C_k$, with $n=4k+1$, let $y$ be the $j$-th element of $J$ from the bottom, where $j=\lceil k/2\rceil$. Then $x<y$ via a chain of length $j$, the distance from $x$ to $y$ in the cover graph is $j$, and
\[
h_P(y)-h_Q(y)\ \ge\ D(C_k,x)\ \sim\ \frac{\pi-2}{4\sqrt{2\pi}}\sqrt n .
\]
Hence parts (a) and (b) of~\cite[Conj.~12.6]{AK25} fail.
\end{corollary}

\begin{proof}
The cover graph of $C_k$ consists of the four chains and the edges $\max I$--$x$, $x$--$\min J$, $\max I$--$\min R_1$ and $\max R_2$--$\min J$; it is a tree, and the only path from $x$ to $y$ runs through $\min J$ and up $J$, so it has length $j$. By the proof of \hyperref[prop:width3]{Proposition~\ref*{prop:width3}}(ii), $\Delta_z=s_z\delta_d$ for $z\in J\cup R_2$, where $\delta_d>0$ is the change of $\E d$, $s_z$ is the slope of $z$, and the slopes sum to $\frac{k+1}2$ on $J$ and $\frac k2$ on $R_2$. Here the slopes are taken in $d$: given $(a,d)$, under both measures the coordinates of $J$ above $d$ are the order statistics of $k-1$ uniform points on $[d,1]$, and those of $R_2$ are the order statistics of $k$ uniform points on $[0,d]$, so the $t$-th element from the bottom has conditional mean $d+(t-1)(1-d)/k$ in $J$ and $td/(k+1)$ in $R_2$, with slopes $1-\frac{t-1}{k}$ and $\frac{t}{k+1}$. Since $J\cup R_2$ carries half of $D$ (\hyperref[thm:M]{Theorem~\ref*{thm:M}} and the symmetry used there), $\delta_d=D/(2k+1)$. For $y$, $s_y=1-\frac{j-1}{k}\ge\frac12$. By Remark~\ref{rem:raw}, $h_P(y)-h_Q(y)=(n+1)\Delta_y+H_Q(y)>(n+1)\frac{D}{2(2k+1)}=D$, as $n+1=2(2k+1)$. The asymptotics are \hyperref[thm:Minf]{Theorem~\ref*{thm:Minf}}.
\end{proof}

\paragraph{Exact values.} For general $M(k_1,k_2,k_3,k_4)$ we condition directly on $(a,d)$, which also covers empty blocks $R_1$ or $R_2$. Given $(a,d)$, the elements of $R_1$ are independent and uniform on $[a,1]$ and those of $R_2$ on $[0,d]$, under both measures; integrating them out gives the factors $(1-a)^{k_2}$ and $d^{k_4}$, equal to $1$ for empty blocks. So the density of $(a,d)$ under $\nu$ is proportional to $a^{k_1-1}(1-a)^{k_2}d^{k_4}(1-d)^{k_3-1}$ on $\{a\le d\}$, and the conditional means are $\frac{k_1+1}{2k_1}a$ on $I$, $\frac{1+a}2$ on $R_1$, $\frac d2$ on $R_2$ and $\frac{(k_3+1)d+k_3-1}{2k_3}$ on $J$, under $\nu$ and under $W\,d\nu$. Hence the moments involved are quotients of finite alternating sums of Beta integrals, and $D$, $H_P(x)$ and both raw sums are exact rational numbers (the ratio $D/\sqrt n$ is in general irrational), computable in milliseconds even for $n$ of a few hundred. For instance $D(M_k,x)/\sqrt n$ equals 0.1090 for $k=4$, 0.1147 for $k=18$, and reaches its largest value over $k\le120$, namely 0.11509, at $k=46$; for larger $k$ the values approach the limit (0.11475 at $k=200$, 0.11455 at $k=400$; limit $0.113857\ldots$, \hyperref[thm:Minf]{Theorem~\ref*{thm:Minf}}).
\newcommand{\MkMaxVal}{0.11509}\newcommand{\MkMaxK}{46}

\begin{proposition}[computer-assisted; the four violations in $M$ formally verified]\label{prop:cert}
The posets of \hyperref[tab:cert]{Table~\ref*{tab:cert}}, with $x$ the distinguished element, violate the stated inequalities. Within the family $M(k_1,k_2,k_3,k_4)$ each is a smallest counterexample, with the largest excess among shapes of its size: for the first three statements over all shapes with $n\le100$, and for (a) over all shapes with $n\le110$. Within the family $C(k_1,k_2,k_3,k_4)$ (all shapes, including empty $R_1$ or $R_2$) they are smallest counterexamples over all shapes with $n\le\WthreeScanN$; for the sharp form this follows from \hyperref[prop:width3]{Proposition~\ref*{prop:width3}}(ii) and the scan of $M$.
\end{proposition}

\begin{table}[ht]\centering\small
\begin{tabular}{lcccc}\toprule
Statement & Poset & $n$ & Value & Bound\\\midrule
\multicolumn{5}{l}{\emph{Four antichains}}\\
$D\le\frac12-\frac1{n+1}$ (sharp form) & $M(4,4,4,4)$ & 17 & 0.449521 & 0.444444 \\
(a) with $|\cdot|$: $\sum|h_P-h_Q|\le n-1$ & $M(5,6,19,18)$ & 49 & 48.003772 & 48.000000 \\
(b): $D\le\frac{n-1}{n+1}$ & $M(15,18,16,18)$ & 68 & 0.973845 & 0.971014 \\
(a): $\sum(h_P-h_Q)_+\le n-1$ & $M(8,22,53,24)$ & 108 & 107.031867 & 107.000000 \\
\midrule
\multicolumn{5}{l}{\emph{Four chains (width three)}}\\
$D\le\frac12-\frac1{n+1}$ (sharp form) & $C(4,4,4,4)$ & 17 & 0.449521 & 0.444444 \\
(a) with $|\cdot|$: $\sum|h_P-h_Q|\le n-1$ & $C(5,8,17,13)$ & 44 & 43.274318 & 43.000000 \\
(b): $D\le\frac{n-1}{n+1}$ & $C(15,18,16,18)$ & 68 & 0.973845 & 0.971014 \\
(a): $\sum(h_P-h_Q)_+\le n-1$ & $C(6,24,47,15)$ & 93 & 92.041190 & 92.000000 \\
\bottomrule\end{tabular}
\caption{Smallest counterexamples in the families $M(k_1,k_2,k_3,k_4)$ and $C(k_1,k_2,k_3,k_4)$, with $x$ the distinguished element. Values are exact rationals, rounded here to six decimals; in each case value $>$ bound holds exactly.}\label{tab:cert}
\end{table}

\noindent The values were computed with the closed formula above and, independently, with a dynamic program over the order ideals of $M(k_1,k_2,k_3,k_4)$; the two agree exactly on every shape tested. Minimality comes from an exhaustive scan of all shapes with the closed formula ($5\,989\,005$ shapes with $n\le110$ for $M$); the scan programs and their logs are archived with the other scripts. The four violations in the family $M$ are also proved in Lean~4 from the definition of average heights (\hyperref[sec:lean]{Section~\ref*{sec:lean}}). For the family $C$, the values were computed with the closed formula of \hyperref[prop:width3]{Proposition~\ref*{prop:width3}} and, independently, with a dynamic program over all order ideals of the poset; the two agree exactly on all $1001$ shapes with $n\le13$ and on every certified shape. By \hyperref[prop:width3]{Proposition~\ref*{prop:width3}}(ii), the width-three violations of the sharp form and of (b) also follow from their formally verified counterparts in $M$. The scripts and logs are archived at \codedoi.

\section{An upper bound of order \texorpdfstring{$\sqrt n$}{sqrt n}}\label{sec:R}

\begin{lemma}\label{lem:assoc}
For $y,z\in Q$, $\Cov_\nu(X_y,X_z)\ge0$.
\end{lemma}

\begin{proof}
The polytope $\cO(Q)$ is closed under coordinatewise maximum and minimum, so its indicator is a multivariate totally positive density of order~2 on $\mathbb R^m$. Such densities are associated: increasing functions are positively correlated~\cite{FKG71,KR80}. Coordinates are increasing functions.
\end{proof}

\begin{lemma}\label{lem:sum}
Under $\nu$, $S=\sum_{y\in Q}X_y$ has the law of a sum of $m$ independent uniform variables on $[0,1]$. In particular $\Var_\nu S=m/12$.
\end{lemma}

\begin{proof}
Choose a uniform linear extension $\sigma$ of $Q$ and then a uniform point of the simplex $\{X_{\sigma(1)}<\dots<X_{\sigma(m)}\}$; this gives a point of law $\nu$. Whatever $\sigma$ is, the sorted coordinates are the order statistics of $m$ independent uniform variables, and $S$ is their sum.
\end{proof}

\begin{lemma}\label{lem:W}
The window length satisfies $\E_\nu W^2\le2(\E_\nu W)^2$.
\end{lemma}
(If $m=0$, then $W=1$ and there is nothing to prove; below $m\ge1$.)

\begin{proof}
The function $W=\min_JX-\max_IX$ is concave on the convex body $K=\cO(Q)$ and nonnegative there. Its superlevel sets $K_t=\{X\in K:W\ge t\}$ are convex and satisfy $(1-\lambda)K_t+\lambda K_s\subseteq K_{(1-\lambda)t+\lambda s}$. By the Brunn--Minkowski inequality~\cite{Gar02}, $\bar F(t)=\nu(W\ge t)$ is log-concave on $[0,\infty)$, with $\bar F(0)=1$. Let $\mu=\E_\nu W=\int_0^\infty\bar F$. The function $\gamma(t)=\log\bar F(t)+t/\mu$ is concave where $\bar F>0$ and $\gamma(0)=0$. So, with $t_0=\sup\{t\ge0:\gamma(t)\ge0\}$, which is at most $1$ because $W\le1$, we have $\bar F(t)\ge e^{-t/\mu}$ for $t\le t_0$ and $\bar F(t)\le e^{-t/\mu}$ for $t>t_0$. Since $\int_0^\infty(\bar F(t)-e^{-t/\mu})\,dt=0$,
\[
\int_0^\infty t\bigl(\bar F(t)-e^{-t/\mu}\bigr)dt=\int_0^\infty(t-t_0)\bigl(\bar F(t)-e^{-t/\mu}\bigr)dt\le0,
\]
because the integrand is nowhere positive. Hence $\E W^2=2\int t\bar F\le2\int te^{-t/\mu}=2\mu^2$. (This is the classical fact that a law with log-concave tail has coefficient of variation at most $1$; we include the short proof.)
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(iii)]
Let $\varepsilon_y=\operatorname{sign}\Delta_y$ and $F=\sum_y\varepsilon_yX_y$. By Lemma~\ref{lem:cov} and the Cauchy--Schwarz inequality,
\[
D(P,x)=\frac{\Cov_\nu(F,W)}{\E_\nu W}\le\sd_\nu(F)\,\frac{\sd_\nu(W)}{\E_\nu W}.
\]
By Lemma~\ref{lem:assoc}, $\Var F=\sum_{y,z}\varepsilon_y\varepsilon_z\Cov(X_y,X_z)\le\sum_{y,z}\Cov(X_y,X_z)=\Var S=\frac m{12}$, using Lemma~\ref{lem:sum}. By Lemma~\ref{lem:W}, $\sd W\le\E W$. This proves $D\le\sqrt{(n-1)/12}$ for $n\ge2$; for $n=1$ both sides vanish. The raw bound follows from Remark~\ref{rem:raw}.
\end{proof}

\begin{proof}[Proof of the last assertion of Theorem~\ref{thm:main}]
The lower bounds come from part~(i) and Remark~\ref{rem:pad}. For the upper bounds, part~(iii) bounds the absolute-value sum. For (a), use $\max\{u+v,0\}\le\max\{u,0\}+v$ for $v\ge0$, then $\sum_y\max\{\Delta_y,0\}=\frac12(D+\sum_y\Delta_y)\le\frac12 D+\frac14$. This gives $\sum_y\max\{h_P(y)-h_Q(y),0\}\le\frac{n+1}2\sqrt{\frac{n-1}{12}}+\frac{3n-1}{4}$.
\end{proof}

\begin{remark}
Combinatorially, $\E_\nu W^2=2e(P_2)/(n(n+1)e(Q))$, where $P_2$ is obtained from $Q$ by inserting a two-element chain $x_1<x_2$ in place of $x$. So Lemma~\ref{lem:W} is the inequality $n\,e(Q)\,e(P_2)\le(n+1)\,e(P)^2$. The window $W$ also appears in the window conjecture of Aires and Kahn~\cite[Conj.~3.1]{AK25}, which asserts $\mathrm{Win}(x)>\varepsilon\Var F(x)$ for a fixed $\varepsilon>0$; in our notation $\mathrm{Win}(x)=\E_PW=\E_\nu W^2/\E_\nu W$, and $F(x)$ is the coordinate $X_x$ under the uniform measure on $\cO(P)$. Henriksson~\cite{Hen26} proposes a proof of this conjecture.
\end{remark}

\section{Series-parallel posets}\label{sec:SP}

The bound $D(P,x)\le\frac12-\frac1{n+1}$ for series-parallel posets (the scalar part of \hyperref[thm:SP]{Theorem~\ref*{thm:SP}}) already follows from the ordinal-sum inequality of Barritz~\cite[\S6.2, eq.~(12)]{Bar26}, which holds without width restriction, together with the case of a disjoint union. What is new below is the two-sided property $(\star)$, which bounds the rising and falling parts separately.

For a pair $(P,x)$ define
\[
\rho^-=\sum_{y\neq x}(-\Delta_y)_+,\quad\rho^+=\sum_{y\neq x}(\Delta_y)_+,\quad
R^-=\tfrac12\E\bigl[X_x-\min_{z\le x}X_z\bigr],\quad R^+=\tfrac12\E\bigl[\max_{z\ge x}X_z-X_x\bigr],
\]
where $X$ is uniform on $\cO(P)$ and $z$ ranges over $x$ and its predecessors (resp.\ successors).

\begin{definition}\label{def:star}
The pair $(P,x)$ has \emph{property $(\star)$} if $\rho^-\le R^-$ and $\rho^+\le R^+$.
\end{definition}

\noindent Since $\E\max_PX=\frac n{n+1}$ and $\E\min_PX=\frac1{n+1}$, property $(\star)$ implies
\[
D(P,x)=\rho^-+\rho^+\le\tfrac12\E\bigl[\max_{z\ge x}X_z-\min_{z\le x}X_z\bigr]\le\frac12-\frac1{n+1}.
\]
Reversing the order of $P$ replaces $X$ by $1-X$, exchanges $\rho^-$ and $\rho^+$, and exchanges $R^-$ and $R^+$, so $(\star)$ is self-dual.

\begin{proposition}\label{prop:closure}
\begin{itemize}
\item[(i)] $(\{x\},x)$ has $(\star)$.
\item[(ii)] If $(P_1,x)$ has $(\star)$, then so has $(P_1\sqcup P_2,x)$ for every poset $P_2$ (disjoint union).
\item[(iii)] If $(P_1,x)$ has $(\star)$, then so has $(P_1\oplus P_2,x)$ for every nonempty $P_2$ (ordinal sum, $P_1$ below $P_2$).
\item[(iv)] If $(P_2,x)$ has $(\star)$, then so has $(P_1\oplus P_2,x)$ for every nonempty $P_1$.
\end{itemize}
\end{proposition}

\begin{proof}
(i) All four quantities vanish.

(ii) The order polytope of $P_1\sqcup P_2$ is $\cO(P_1)\times\cO(P_2)$, and similarly for $Q$. So $\Delta_y$ is unchanged on $P_1-x$ and vanishes on $P_2$, and $R^\pm$ are unchanged.

(iii) Let $n_i=|P_i|$, $n=n_1+n_2$ and $c=\frac{n_1+1}{n+1}$. A linear extension of $P$ is one of $P_1$ on the positions $1,\dots,n_1$ followed by one of $P_2$; the same holds for $Q=(P_1-x)\oplus P_2$ with $n_1-1$ in place of $n_1$. Hence $h_P=h_{P_1}$ and $h_Q=h_{P_1-x}$ on $P_1-x$, while $h_P=n_1+h_{P_2}$ and $h_Q=n_1-1+h_{P_2}$ on $P_2$.
\begin{itemize}
\item For $y\in P_2$, writing $h=h_{P_2}(y)\le n_2$, we get $\Delta_y=\frac{n_1+h}{n+1}-\frac{n_1-1+h}{n}=\frac{n_2+1-h}{n(n+1)}>0$.
\item For $y\in P_1-x$, let $H=H_{P_1}(y)$, $H'=H_{P_1-x}(y)$ and $\Delta^1_y=H-H'$. Then
\[
\Delta_y=cH-\tfrac{n_1}{n}H'=c\,\Delta^1_y+\frac{n_2}{n(n+1)}H'.
\]
\end{itemize}
\emph{Rising part.} By the two displays, $(-\Delta_y)_+\le c(-\Delta^1_y)_+$ on $P_1-x$, and $-\Delta_y<0$ on $P_2$, so $\rho^-(P)\le c\,\rho^-(P_1)$. All predecessors of $x$ lie in $P_1$, and the restriction of a uniform linear extension of $P$ to $P_1$ is a uniform linear extension of $P_1$ in the same positions. Hence $R^-(P)=c\,R^-(P_1)$, and $\rho^-(P)\le R^-(P)$.

\emph{Falling part.} Using $\sum_{y\in P_1-x}H'=\frac{n_1-1}2$ and $\sum_{y\in P_2}(n_2+1-h_{P_2}(y))=\frac{n_2(n_2+1)}2$,
\[
\rho^+(P)\le c\,\rho^+(P_1)+\frac{n_2(n_1-1)+n_2(n_2+1)}{2n(n+1)}=c\,\rho^+(P_1)+\frac{n_2}{2(n+1)}.
\]
By hypothesis, $\rho^+(P_1)\le R^+(P_1)\le\frac12\E_{P_1}[\max_{P_1}X-X_x]=\frac{n_1-h_{P_1}(x)}{2(n_1+1)}$, so $\rho^+(P)\le\frac{n-h_{P_1}(x)}{2(n+1)}$. On the other hand every element of $P_2$ is a successor of $x$, and the last position of a linear extension of $P$ is in $P_2$, so $\max_{z\ge x}X_z$ has expectation $\frac n{n+1}$ and $R^+(P)=\frac{n-h_P(x)}{2(n+1)}$ with $h_P(x)=h_{P_1}(x)$. Hence $\rho^+(P)\le R^+(P)$.

(iv) The dual of $P_1\oplus P_2$ is $P_2^*\oplus P_1^*$, with $x$ in the lower summand; apply (iii) and self-duality.
\end{proof}

A poset is \emph{series-parallel} if it can be built from one-element posets by disjoint unions and ordinal sums; equivalently, it contains no induced subposet isomorphic to the four-element poset $N$~\cite{VTL82}.

\begin{theorem}\label{thm:SP}
If $P$ is series-parallel, then for every $x\in P$, $(P,x)$ has $(\star)$, and in particular
\[
\sum_{y\neq x}|H_P(y)-H_{P-x}(y)|\le\frac12-\frac1{n+1}.
\]
The bound is attained when $x$ is a least or a greatest element.
\end{theorem}

\begin{proof}
By induction on $n$. If $n=1$ use Proposition~\ref{prop:closure}(i). Otherwise $P$ is a disjoint union or an ordinal sum of two smaller nonempty series-parallel posets, and $x$ lies in one of them, which has $(\star)$ by induction. Apply (ii), (iii) or (iv). For $x$ a least element, $\Delta_y=\frac{n-h_Q(y)}{n(n+1)}>0$ for all $y$, with sum $\frac{n-1}{2(n+1)}=\frac12-\frac1{n+1}$; the case of a greatest element is dual.
\end{proof}

The poset $M_4$ is not series-parallel: $\{i,r_1,r_2,j\}$ with $i\in I$, $r_1\in R_1$, $r_2\in R_2$, $j\in J$ induces an $N$. By \hyperref[prop:cert]{Proposition~\ref*{prop:cert}}, $(\star)$ and the bound of \hyperref[thm:SP]{Theorem~\ref*{thm:SP}} fail for it.

\section{Formal verification}\label{sec:lean}

The four violations of \hyperref[prop:cert]{Proposition~\ref*{prop:cert}} in the family $M$ are proved in Lean~4 (toolchain \texttt{v4.36.0}) with Mathlib (tag \texttt{v4.36.0}), with no \texttt{sorry}, no \texttt{native\_decide}, and only the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The statements use the literal definitions: a linear extension of a finite set $s$ of a partially ordered type is a bijection $s\simeq\{0,\dots,|s|-1\}$ that preserves the strict order, $h(s,y)$ is the average of its value at $y$ plus one, and $Q$ is the subposet on the complement of $x$. The poset $M(k_1,k_2,k_3,k_4)$ is the blow-up of the five-element poset of \hyperref[fig:M]{Fig.~\ref*{fig:M}}. The width-three family $C$ is not formalized; its violations of the sharp form and of (b) follow from the formalized ones through \hyperref[prop:width3]{Proposition~\ref*{prop:width3}}, whose proof is not formalized.

The proof has three layers. First, for any finite poset, removing the top element of a linear extension gives recursions for the number of linear extensions and for the position sums. Second, for the blow-up of any finite block poset, these recursions reduce to recursions on vectors of block counts, so that $h$ is constant on blocks and the subposet $Q$ is the blow-up with an empty block for $x$. Third, tables of values on the admissible count vectors (at most a few thousand) are generated outside Lean; the Lean kernel checks by \texttt{decide} that they satisfy the recursions, and a proved soundness lemma turns this check into the values of $e$ and $h$. The rational sums are then evaluated by \texttt{norm\_num}. The sources are archived at \codedoi.

\section{Open questions}\label{sec:open}

\begin{enumerate}
\item What is $c^*=\limsup_n n^{-1/2}\max_{P,x}D(P,x)$? We know that $\gstar\le c^*\le 0.2887$ (\hyperref[thm:main]{Theorems~\ref*{thm:main}} and~\hyperref[thm:shift]{\ref*{thm:shift}}); the largest value of $D/\sqrt n$ found in the family $M_k$ ($k\le120$) is $\MkMaxVal$, at $k=\MkMaxK$.
\item For fixed width $w\ge3$, what is $c^*_w=\limsup_n n^{-1/2}\max D(P,x)$ over posets of width $w$? \hyperref[prop:width3]{Proposition~\ref*{prop:width3}} gives $c^*_3\ge\gstar$, while $\max D<1$ in width two~\cite{Bar26}. Is $c^*_3=c^*$?
\item For which classes beyond series-parallel posets does the sharp bound $\frac12-\frac1{n+1}$ hold?
\end{enumerate}

\paragraph{Computations.} The exhaustive check for $n\le8$ mentioned in the introduction enumerates all naturally labeled posets with a dynamic program over order ideals, in exact integer arithmetic. All scripts, logs and the Lean sources are archived at \codedoi.

\paragraph{Note on the preparation of this paper.} The proofs, programs, Lean formalization and text of this paper were produced with an AI system (Claude Opus~5.5, Anthropic), under the author's direction. The proofs were checked in independent AI reviews; the exact values of \hyperref[sec:M]{Section~\ref*{sec:M}} were recomputed with independent programs, and the four counterexamples of \hyperref[sec:lean]{Section~\ref*{sec:lean}} are verified in Lean~4.

\end{document}